\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\allowdisplaybreaks[2]
\hypersetup{pdftitle={The exact sim-width of triangular graphs},pdfauthor={Joshua Wicoff},pdfkeywords={sim-width, triangular graph, branch decomposition, matching Ramsey number}}
\newcommand{\simw}{\operatorname{simw}}

\title{\vspace{-1.2cm}\Large\bfseries The exact sim-width of triangular graphs}
\author{Joshua Wicoff\\[3pt]\small Independent Researcher\\[-1pt]
\small \href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad
\href{mailto:joshuawicoff@gmail.com}{joshuawicoff@gmail.com}}
\date{\small 31 December 2026\quad /\quad Preprint v1.0\quad /\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\begin{abstract}
\noindent We determine the sim-width of every triangular graph, answering Open Problem 6 of Brettell, Munaro, Paulusma and Yang. A cut of the line graph of a complete graph gives a two-colouring of the underlying pairs. We show that the cut value is the minimum of the two ordinary matching numbers and one third of the ground-set size rounded down. The three-colour matching Ramsey theorem then forces a large cut in every decomposition. Its extremal colouring yields a decomposition attaining the same bound.
\end{abstract}
\noindent{\small\textbf{Keywords}\quad sim-width, triangular graph, branch decomposition, matching Ramsey number.\\
\textbf{2020 MSC}\quad 05C75, 05C55, 05C70.}

\section{The width and its threshold}
Write $T(n)=L(K_n)$ for the graph whose vertices are the pairs of an $n$-element set. Two distinct pairs are adjacent when they intersect. Brettell, Munaro, Paulusma and Yang \cite[Lemma 33 and Open Problem 6]{bmpy} gave bounds $\lceil n/6\rceil$ and $\lceil 2n/3\rceil$ for $n>12$ and asked for the exact sim-width.

\begin{theorem}\label{main}
For every integer $n\ge 3$,
\[
  \simw(T(n))=\left\lfloor\frac{n+2}{4}\right\rfloor .
\]
For $0\le n\le 2$ the width is zero. The first order with width at least $k$ is $3$ for $k=1$ and $4k-2$ for every integer $k\ge2$.
\end{theorem}

A branch decomposition is a tree of maximum degree three whose leaves correspond bijectively to graph vertices. Each tree edge displays a cut by separating the leaves into two sets. The sim-value of a cut is the largest number of crossing edges forming an induced matching in the whole graph. In particular, edges within either side can obstruct the matching. The width is the largest cut value in the tree, and sim-width minimizes this over trees. We use width zero for graphs of order at most one.

For a cut of $T(n)$ colour the pairs of the ground set red or blue according to their side, and call the spanning colour graphs $R$ and $B$. A crossing adjacency consists of intersecting edges of opposite colours. Its three points form a mixed triangle, one containing both colours. Conversely every mixed triangle supplies such an adjacency. Two crossing adjacencies are compatible exactly when their triples are disjoint. A shared point would give a repeated line-graph vertex or an extra edge between endpoints. Thus the cut value equals the maximum packing size of vertex-disjoint mixed triangles.

This support argument gives the bound $\lfloor n/3\rfloor$, as in the proof of Lemma 6.4 of Nikabadi and Rz\k{a}\.{z}ewski \cite{nr} at $t=2$. Their Theorem 1.5 addresses the asymptotic question for general line graphs. See also Dallard et al.\ \cite{dallard} for bounds via tree-independence. Here we determine when the support bound can be attained at a given cut and then optimize over all trees.

\section{Packing mixed triangles}
Write $\nu$ for ordinary matching number.
\begin{lemma}\label{pack}
In every red-blue colouring of the edges of $K_n$ the maximum number of vertex-disjoint mixed triangles is
\[
  \min\{\lfloor n/3\rfloor,\nu(R),\nu(B)\}.
\]
\end{lemma}
\begin{proof}
Each triple supplies one edge of each colour and uses three points. For the reverse inequality suppose $n\ge3k$ and both colours have matchings of size $k$. Induct on $k$, starting with $k=0$. For $k>0$ choose a red matching $M$ and a blue matching $N$, each of size $k$, maximizing the number of distinct points covered by their union. Let $X,Y,D,Z$ be, respectively, the points covered only by $M$, only by $N$, by both, and by neither.

We delete one mixed triangle leaving a matching of size at least $k-1$ in each colour. The two remaining matchings may overlap. Since $n-3\ge 3(k-1)$, induction will then finish the proof.

Suppose first that $D$ and $Z$ are nonempty. Take $y\in D$, $z\in Z$, swapping colours if necessary so that $yz$ is red. Let $xy\in M$. If $x\in D$, replacing $xy$ by $yz$ gains $z$ without losing $x$, a contradiction. Hence $x\in X$. Also $xz$ is blue, since otherwise replacing $xy$ by $xz$ gains $z$ while $y$ remains covered by $N$. Deleting $xyz$ loses just $xy$ from $M$ and just the edge at $y$ from $N$.

In every remaining case $|X|,|Y|\ge k$. If $D$ is empty both sizes are $2k$. If $Z$ is empty each size is $n-2k\ge k$. If no edge of $M$ has both ends in $X$ and no edge of $N$ has both ends in $Y$, counting the $k$ edges of each matching shows that all edges of $M$ join $X$ to $D$ and all edges of $N$ join $Y$ to $D$. Delete any point of $D$ and its two partners.

Otherwise, swapping colours if necessary, take $ab\in M$ with $a,b\in X$. If some edge from $\{a,b\}$ to $u\in Y$ is blue, delete $abu$. This loses just $ab$ and the edge of $N$ through $u$.

It remains that all edges from $\{a,b\}$ to $Y$ are red. Take $u\in Y$ with $uv\in N$. Delete the mixed triangle $auv$. Only $uv$ is lost from $N$. If $v\in Y$, only $ab$ is lost from $M$. If $v\in D$, $M$ loses $ab$ and a different edge through $v$. In this case $k\ge2$, so some $w\in Y\setminus\{u\}$ survives. Now $b$ is free and $w$ was never covered by $M$. Adding $bw$ restores a red matching of size $k-1$.
\end{proof}

\section{The lower bound and the attaining tree}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $k\ge2$ and $n\ge4k-2$, so $n\ge3k$. Suppose every cut in a decomposition has value less than $k$. By Lemma~\ref{pack}, at each tree edge we may choose a side whose pairs have matching number at most $k-1$. Orient the tree edge away from that side.

A finite oriented tree has a sink. No leaf can be a sink, since opposite a single leaf is $K_n$ minus one edge, containing a complete graph on $n-1\ge 2k$ points. Remove an internal sink. The at most three components partition the leaves, and each component is the chosen small side at its incident edge. Colour the pairs of $K_n$ by the components, allowing empty colours. Each colour has matching number at most $k-1$, contrary to the Cockayne--Lorimer theorem \cite{cl},
\[
  R(kK_2,kK_2,kK_2)=k+1+3(k-1)=4k-2.
\]
We use the theorem in the form proved independently by Xu, Yang and Zhang \cite[Theorems 1--2]{xyz}, who discuss a missed case in the original argument. For $k=1$ and $n\ge3$ a leaf cut suffices.

For $n\ge4$ set $w=\lfloor(n+2)/4\rfloor$. Partition the points into parts $A,B,C$ of sizes $n-2w,w,w$. Since $2\le n-2w\le 2w+1$, the three classes below are nonempty. Use the classical matching Ramsey colouring \cite{cl,xyz}, assigning a pair to the last part it meets in the order $A,B,C$. The pairs inside $A$ have matching number at most $\lfloor|A|/2\rfloor\le w$. Those meeting $B$ but avoiding $C$ have matching number at most $|B|=w$, and those meeting $C$ have matching number at most $|C|=w$.

Attach to one central node a rooted full binary tree for each class, with its pairs as leaves. Attach a singleton class directly as a leaf. At every tree edge, including edges inside a class tree, the side away from the centre lies in a single class. Its matching number is at most $w$, so every cut has value at most $w$.

When $w\ge2$ we have $n\ge4w-2$, as required for the lower bound. For $n=4,5$ use the leaf lower bound. For $n=3$ the three-leaf star has width one. For $n\le2$ there is at most one line-graph vertex.
\end{proof}

For example, orders six through nine all have width two. At order nine, parts of sizes $5,2,2$ give the first strict improvement over the support bound $\lfloor n/3\rfloor$.

\section*{Authorship and disclosures}
Joshua Wicoff directed the research and approved public release. OpenAI's GPT Astra generated the proofs and manuscript and performed the mathematical checks, including a separate AI review. No independent human verification of the proofs is claimed. The author received no external funding and declares no competing interests.

\end{document}